\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=28mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,booktabs,tabularx}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\rank}{rank}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Equivariant arrangements]{Reconstruction of Equivariant Arrangements and Higher Lifting Obstructions}
\author{Fangkai Cai}
\begin{document}
\begin{abstract}
Let a finite group act on a finite index set $I$ and a coefficient module $A$. For an equivariant family $\mathcal A=(A_S)_{\varnothing\ne S\subseteq I}$ of submodules of $A$ such that $A_S\le A_T$ whenever $S\subseteq T$, we ask which prescribed maps $f_q:V_q\to H^{q+1}(C^\bullet(\mathcal A))$ can be realized simultaneously as \v{C}ech connecting homomorphisms, with $V_q$ identified with the degree-$q$ cohomology of the coarse arrangement.
When the coarse arrangement may be chosen, the criterion is surjectivity in the highest prescribed degree and the existence of an equivariant cochain map $P\to C^\bullet(\mathcal A)$ with $H^0(P)=0$ that induces each $f_q$ under an equivariant identification $V_q\cong H^{q+1}(P)$. For a prescribed coarse arrangement, we give a criterion in terms of its relation modules.
\end{abstract}
\maketitle

\section{Equivariant arrangements and the realization theorem}\label{sec:main}
Let $G$ be an abelian group and $N_1,\ldots,N_n$ subgroups of $G$. Suppose that $a_i\in G/N_i$ for each $i$ and that $a_i$ and $a_j$ have the same image in $G/(N_i+N_j)$ whenever $i\ne j$. By~\cite[Eq.~(5.1)]{GI}, the $a_i$ have a common representative in $G$ if and only if their class in the first \v{C}ech cohomology group of the kernel sheaf vanishes. We ask which families of homomorphisms can occur as the connecting homomorphisms of a single equivariant arrangement with a prescribed coefficient diagram. Even when each map can be realized without a group action, the equivariant choices may have to satisfy higher compatibility conditions.

Let $\Delta$ be a finite group acting on $I=\{1,\ldots,n\}$, with $n\ge2$ and $m=n-1$.
Take $\Lambda=\mathbb Z$ or a field $k$, and write $D=\Lambda[\Delta]$. Except for free representations and resolutions, the modules used here are finite abelian groups over the integers and finite-dimensional vector spaces over a field. For each nonempty subset $S$ of $I$, the submodules assigned to $S$ are $\Lambda$-submodules and must be invariant under the stabilizer of $S$.

Let $A$ be a $D$-module and $\mathcal A=(A_S)_{\varnothing\ne S\subseteq I}$ a family of $\Lambda$-submodules of $A$. Suppose that
\[
 A_S\le A,\qquad S\subseteq T\ \Longrightarrow\ A_S\le A_T,\qquad
 \sigma A_S=A_{\sigma S}\quad(\sigma\in\Delta).
\]
A face is a nonempty subset of $I$. For a covariant diagram $\mathcal M$ on the faces, we use the cochain convention of~\cite[Section~1]{GI}. Take the component on each face in increasing index order and extend cochains by alternation, setting them to zero on tuples with repeated indices. For $S\subseteq T$, write $\rho_{S,T}:\mathcal M(S)\to\mathcal M(T)$ for the structure map. The coefficient diagram $\mathcal A$ has value $A_S$ on $S$ and inclusions as its structure maps. Then
\begin{equation}\label{eq:co}
\begin{aligned}
 C^q(\mathcal M)&=\bigoplus_{|S|=q+1}\mathcal M(S),\\
 (dx)_T&=\sum_{\nu=0}^{q+1}(-1)^\nu
  \rho_{T_\nu,T}(x_{T_\nu}),\qquad
 T=(t_0,\ldots,t_{q+1}),\quad T_\nu=(t_0,\ldots,\widehat{t_\nu},\ldots,t_{q+1}),\\
 (\sigma x)_{i_0\ldots i_q}&=\sigma x_{\sigma^{-1}i_0\ldots\sigma^{-1}i_q}.
\end{aligned}
\end{equation}
The action on cochains is defined for diagrams with $\Lambda$-linear isomorphisms $\sigma:\mathcal M(S)\to\mathcal M(\sigma S)$ that satisfy the group law and the compatibility $\sigma\rho_{S,T}=\rho_{\sigma S,\sigma T}\sigma$. The group action on ordered indices commutes with deletion at a specified position, so $d$ is equivariant. Write $H^q(\mathcal M)=H^q(C^\bullet(\mathcal M))$. Set $C=C^\bullet(\mathcal A)$ and abbreviate $A_i=A_{\{i\}}$.
\paragraph{\v{C}ech cohomology for a fixed cover}
Given a space $X$ with a finite open cover $\mathcal U=(U_i)_{i\in I}$ and a sheaf of abelian groups $\mathcal F$, set $U_S=\bigcap_{i\in S}U_i$.
Taking $\mathcal M(S)=\mathcal F(U_S)$ with restrictions of sections as the structure maps gives
\[
 \check C^q(\mathcal U,\mathcal F)
 =\bigoplus_{|S|=q+1}\mathcal F(U_S),\qquad
 \check H^q(\mathcal U,\mathcal F)
 =H^q\bigl(\check C^\bullet(\mathcal U,\mathcal F),d\bigr),
\]
where $d$ is given by~\eqref{eq:co}. We fix the cover throughout and do not pass to a limit over refinements.

Let $G$ be a $\Lambda$-module and $N_i\le G$ for each $i\in I$. The observation at $i$ is the quotient map $G\to G/N_i$, with kernel $N_i$. Write
\[
 N_\Sigma(S)=\sum_{i\in S}N_i,\qquad
 N_\cap(S)=\bigcap_{i\in S}N_i .
\]
Equip the poset of submodules of $G$ with the upper-set topology, and set
$U_L=\{D'\le G:L\subseteq D'\}$,
$X=\bigcup_i U_{N_i}$, and $\mathcal U=(U_{N_i})_{i\in I}$.
On an open set $O\subseteq X$, define the kernel sheaf by
\[
 \mathcal F_N(O)=
 \{(x_L)_{L\in O}:x_L\in L,\ x_L=x_{L'}\ \text{if } L\subseteq L'\}.
\]
The restriction maps are coordinate projections. Compatible local families glue uniquely pointwise. For any comparable pair, a member of the open cover containing the smaller point also contains the larger one, so the glued family still satisfies the compatibility condition. For $L\in X$, the open set $U_L$ has least element $L$, so evaluation at that coordinate and formation of a constant family are inverse operations. Hence
\[
 \bigcap_{i\in S}U_{N_i}=U_{N_\Sigma(S)},\qquad
 \mathcal F_N(U_{N_\Sigma(S)})\cong N_\Sigma(S)=\mathcal N(S).
\]
Under this identification, the restriction maps are inclusions, so
\[
 C^\bullet(\mathcal N)\cong\check C^\bullet(\mathcal U,\mathcal F_N),
 \qquad H^q(\mathcal N)\cong\check H^q(\mathcal U,\mathcal F_N).
\]
For sums of subgroups this differential agrees with the one in~\cite[Section~2.2, Eqs.~(11)--(13)]{Mas}.
If $\Delta$ acts $\Lambda$-linearly on $G$ with $\sigma N_i=N_{\sigma i}$, the action $L\mapsto\sigma L$ sends $U_L$ to $U_{\sigma L}$, and the above isomorphisms are equivariant for the action in~\eqref{eq:co}.

Explicitly, set $G_i=G/N_i$ and $\pi_i(g)=g+N_i$. The tuple of values $a=(g_i+N_i)_i$ is pairwise compatible if the two values for each pair $i,j$ with $i\ne j$ have the same image in $G/N_\Sigma(\{i,j\})$ under the quotient maps. Equivalently, $u_{ij}=g_j-g_i$ lies in $N_\Sigma(\{i,j\})$ for every such pair. In that case,
\[
 (du)_{ijk}=u_{jk}-u_{ik}+u_{ij}=0,\qquad
 \omega(a)=[u]\in\check H^1(\mathcal U,\mathcal F_N).
\]
Replacing $g_i$ by $g_i+n_i$, where $n_i\in N_i$, changes $u$ to $u+dn$.
Thus $\omega(a)$ is independent of the choice of representatives, and
\[
 \omega(a)=0\iff
 (\exists\, n_i\in N_i)\ (\forall i,j)\ g_i-n_i=g_j-n_j
 \iff (\exists\,g\in G)\ (\forall i)\ \pi_i(g)=a_i .
\]
If $g$ is a common representative, the set of all common representatives is $g+N_\cap(I)$.

\paragraph{Equivariant realization}
\begin{definition}\label{def:configuration}
A realization consists of a short exact sequence of $D$-modules $0\to A\to G\xrightarrow{p}\bar G\to0$ and submodules $N_i\le G$ satisfying $\sigma N_i=N_{\sigma i}$. Identifying $A$ with its image in $G$, we require
\begin{equation}\label{eq:face}
 N_\Sigma(S)=\sum_{i\in S}N_i,\qquad A\cap N_\Sigma(S)=A_S
 \quad(\varnothing\ne S\subseteq I).
\end{equation}
Call $(G;(N_i)_i)$ the fine arrangement and $(\bar G;(\bar N_i)_i)$ the coarse arrangement, where $\bar N_i=p(N_i)$. The projection from fine to coarse values is
\[
 \rho_i:G/N_i\longrightarrow\bar G/\bar N_i,\qquad
 g+N_i\longmapsto p(g)+\bar N_i .
\]
This projection is well defined by $p(N_i)=\bar N_i$. Set $\mathcal N(S)=N_\Sigma(S)$ and $\bar{\mathcal N}(S)=p(N_\Sigma(S))=\bar N_\Sigma(S)$. The connecting homomorphism
\[
 \delta_q:H^q(\bar{\mathcal N})\longrightarrow H^{q+1}(C)
\]
is induced by the short exact sequence of cochain complexes obtained from $0\to\mathcal A\to\mathcal N\to\bar{\mathcal N}\to0$. For a cocycle $x\in C^q(\bar{\mathcal N})$, take a lift $y\in C^q(\mathcal N)$ with $py=x$ and set $\delta_q[x]=[dy]$. By $p\,dy=dx=0$, the cochain $dy$ takes values in $\mathcal A$. If $x'=x+dz$, choose a lift with $p\widetilde z=z$. Then any lift $y'$ satisfies $y'=y+d\widetilde z+b$, where $b\in C^q(\mathcal A)$, so $dy'-dy=db$. In degree zero, take $z=0$.
\end{definition}
Applying the same construction to the coarse arrangement in $\bar G$ gives $\bar{\mathcal U}$ and $\mathcal F_{\bar N}$. The domain of $\delta_q$ can be written as $\check H^q(\bar{\mathcal U},\mathcal F_{\bar N})$. The two covers have the same index set. The same connecting homomorphism can also be computed entirely on the cover $\mathcal U$ of the fine arrangement. On an open set $O\subseteq X$, define $\mathcal F_A(O)$ and $\mathcal F_p(O)$ by the same compatible-family rule as for $\mathcal F_N(O)$, using $A\cap L$ and $p(L)$, respectively, at each $L\in O$, with coordinate projections as restrictions. The restriction maps induced by inclusions give a commutative diagram whose row for each intersection is
\[
 0\longrightarrow A\cap N_\Sigma(S)
 \longrightarrow N_\Sigma(S)\xrightarrow{p}p(N_\Sigma(S))
 \longrightarrow0.
\]
The three corresponding \v{C}ech complexes thus form a short exact sequence. The rightmost complex agrees face by face with the complex of the coarse arrangement, since
$p(N_\Sigma(S))=\sum_{i\in S}\bar N_i$ and the structure maps are all inclusions. Termwise surjectivity follows because each intersection indexed by a nonempty set has a least element. For a pairwise compatible tuple of coarse values $\bar a$, write $\bar\omega(\bar a)$ for its class from the coarse arrangement. By~\cite[Proposition~5.1]{GI}, the obstruction to a compatible lift is
\[
 \eta(\bar a)=\delta_1\bigl(\bar\omega(\bar a)\bigr)\in H^2(C).
\]
This class vanishes if and only if there is a pairwise compatible tuple of fine values $a$ satisfying $(\prod_i\rho_i)(a)=\bar a$. This condition only asks for a compatible lift. The realization problem below instead prescribes the values of all $\delta_q$ under the given identifications.
Let $D$-modules $V_q$ and $D$-linear maps $f_q:V_q\to H^{q+1}(C)$ be given for $0\le q<m$. If there is an arrangement as above with $D$-linear isomorphisms
\[
 \theta_q:V_q\xrightarrow{\sim}H^q(\bar{\mathcal N}),\qquad
 \delta_q\theta_q=f_q\quad(0\le q<m),
\]
then we say that these maps can be realized simultaneously. Without a group action, the maps can be realized simultaneously if and only if $f_{m-1}$ is surjective~\cite[Theorem~1.1(i) and Corollary~3.1]{GI}. In the equivariant case, both the representatives of the cohomology classes and the relations among them must satisfy the constraints imposed by the group action.

\begin{theorem}[Equivariant reconstruction]\label{thm:rebuild}
For any $I,\Delta,\Lambda,\mathcal A,(V_q,f_q)_{0\le q<m}$ as above, if the coarse arrangement may be chosen, simultaneous realization is equivalent to the following two conditions.
\begin{enumerate}
 \item $f_{m-1}$ is surjective.
 \item There exist a complex $P$ of $D$-modules concentrated in $[0,m]$, whose terms are finite abelian groups in the integer case and finite-dimensional vector spaces in the field case, and a $D$-linear cochain map $a:P\to C$ satisfying
 \begin{equation}\label{eq:cohom}
 H^0P=0,\qquad \eta_q:V_q\xrightarrow{\sim}H^{q+1}P,\qquad
 H^{q+1}(a)\eta_q=f_q\quad(0\le q<m)
 \end{equation}
 where each $\eta_q$ is a $D$-linear isomorphism.
\end{enumerate}
\end{theorem}

The construction in the converse direction gives actual submodules and the intersection equalities~\eqref{eq:face} on each face. If the coarse arrangement is also specified, one must use the facewise image equalities in Theorem~\ref{thm:fixed}. The condition on complexes can be checked using the spectral sequences of a series of mapping cones in Theorem~\ref{thm:spec}. The successive steps depend on one another, and the indeterminacy of threefold extensions is described in Theorem~\ref{thm:triple}.

For the group of order two in characteristic two, dimensions determine the lifting conditions for certain complexes. We use the cochain shift $T[s]^i=T^{i+s}$ with differential $(-1)^sd_T$. Assume $1\le s$, $d\ge2$, and $s+d\le m$. By convention, $V_q=0$ for $q\notin[0,m-1]$. Suppose that $H^jC$ and $V_{j-1}$ both vanish outside $[s,s+d]$. Set
\begin{equation}\label{eq:relative}
 T=C[s],\quad X_i=V_{s+i-1},\quad Y_i=H^iT,\quad
 \varphi_i=f_{s+i-1}:X_i\to Y_i \qquad(0\le i\le d).
\end{equation}
If $Y_i=0$ for $0<i<d$, canonical truncation gives the following distinguished triangle in the bounded derived category of finitely generated $D$-modules:
\begin{equation}\label{eq:end}
 Y_0\longrightarrow T\longrightarrow Y_d[-d]
 \xrightarrow{\kappa}Y_0[1].
\end{equation}

\begin{theorem}[Rank criterion for cohomology at the two ends]\label{thm:rank}
Under the hypotheses of~\eqref{eq:relative}, suppose that $\operatorname{char}k=2$ and $\Delta=C_2$, that each of $X_i,Y_i$ is a trivial module, and that $Y_i=0$ for $0<i<d$. Let $\xi$ denote the generator of $\Ext^1_D(k,k)$ given by the periodic resolution, and write
$\kappa=K_T\xi^{d+1}$, $K_T:Y_d\to Y_0$. Then simultaneous realization is possible if and only if $f_{m-1}$ is surjective and
\begin{equation}\label{eq:rank}
 \rank\bigl(X_d\xrightarrow{\varphi_d}Y_d\xrightarrow{K_T}Y_0
                 \twoheadrightarrow Y_0/\im\varphi_0\bigr)
 \le\sum_{i=1}^{d-1}\dim_k X_i .
\end{equation}
\end{theorem}

The action on the terms of the complex may be nontrivial. Section~\ref{sec:rank} gives, for each $d\ge2$, a diagram of submodules with $d_{d+1}\ne0$. For another source of higher obstructions in realization problems, Benson, Krause, and Schwede~\cite{BKS} study graded modules over the Tate cohomology ring. Here we fix the target diagram on faces and require the connecting homomorphisms to come from the same family of submodules.

\paragraph{Use of AI}
The author used OpenAI's Codex to translate the manuscript into English,
review the mathematical arguments, revise the exposition, check references
and prepare the accompanying verification script.

\section{Relation modules and fixed coarse arrangements}\label{sec:fixed}

Let $\varepsilon:F\twoheadrightarrow\bar G$ be equivariant, where
\[
 F=F_*\oplus\bigoplus_{i\in I}F_i,\qquad
 \sigma F_i=F_{\sigma i},\quad \varepsilon(F_i)=\bar N_i .
\]
$F_*$ is a $\Delta$-invariant direct summand. Write
\[
 F_S=\bigoplus_{i\in S}F_i,\qquad R=\ker\varepsilon,\qquad
 R_S=R\cap F_S,\qquad
 \mathcal F(S)=F_S,\quad\mathcal R(S)=R_S ,
\]
with inclusions as the structure maps of both diagrams.
Even when $S=I$, $F_S$ does not contain the extra summand $F_*$. Here $\mathcal F$ is a diagram of direct summands and belongs to a different category from the kernel sheaf $\mathcal F_N$.

\begin{lemma}\label{lem:relation}
The short exact sequence $0\to\mathcal R\to\mathcal F\to\bar{\mathcal N}\to0$ gives
\begin{equation}\label{eq:shift}
 H^0(\mathcal R)=0,\qquad
 \kappa_q:H^q(\bar{\mathcal N})\xrightarrow{\sim}H^{q+1}(\mathcal R)
 \quad(q\ge0).
\end{equation}
If $\phi:F\to G$ is an equivariant lift with $p\phi=\varepsilon$, $N_i=\phi(F_i)$, and $h=\phi|_R:R\to A$, then
\begin{equation}\label{eq:actual}
 A\cap N_\Sigma(S)=h(R_S),\qquad
 \delta_q=H^{q+1}(h_\bullet)\kappa_q ,
\end{equation}
where $h_\bullet$ takes values facewise in the diagram of actual intersections of submodules.
\end{lemma}

\begin{proof}
For a nonempty proper face $L$, let $M^{(L)}$ be the diagram with value $M$ on faces $S\supseteq L$ and zero elsewhere, with identity maps between faces containing $L$ and zero maps otherwise. Choose $o\notin L$, set $(Hx)_J=x_{oJ}$ on cochains of positive degree, and take the operator to be zero in degree zero. Expanding the alternating sum gives
\[
 (Hdx)_J=x_J-\sum_\nu(-1)^\nu x_{o,J\setminus j_\nu}
          =x_J-(dHx)_J .
\]
In degree zero, this uses $x_o=0$. Hence $\mathcal F=\bigoplus_i F_i^{(\{i\})}$ has zero cohomology. The contraction need not be equivariant; the isomorphism~\eqref{eq:shift} from the long exact sequence is equivariant by naturality.
Also, $\phi(v)\in A$ if and only if $\varepsilon(v)=0$, so $\phi(F_S)\cap A=\phi(R_S)$. For a cocycle $x$, choose a cochain lift $y$ with $\varepsilon y=x$. Then
\[
 \kappa_q[x]=[dy],\qquad
 \delta_q[x]=[d\phi(y)]=[h_\bullet(dy)] .
\]
\end{proof}

Fix $\bar G,(\bar N_i),A,\mathcal A$. For $\bar N_i,A_i,\bar G$, choose finite $\Lambda$-generating families $v_{ia},a_{ib},w_c$, respectively. Take a free $\Lambda$-module with basis and images specified as follows:
\[
\begin{array}{c|ccc}
 & e_{\gamma ia} & z_{\gamma ib} & e^*_{\gamma c}\\ \hline
 \text{Direct summand}&F_{\gamma i}&F_{\gamma i}&F_*\\
 \varepsilon&\gamma v_{ia}&0&\gamma w_c
\end{array}
\qquad(\gamma\in\Delta).
\]
The group acts by left multiplication on the first subscript. This gives a free $D$-module $F$ and an equivariant surjection $\varepsilon$.

\begin{theorem}[Fixed coarse arrangements]\label{thm:fixed}
For $0\le q<m$, let $D$-linear maps $f_q:H^q(\bar{\mathcal N})\to H^{q+1}(C)$ be given. A realization with the specified coarse arrangement as its quotient, satisfying~\eqref{eq:face} and $\delta_q=f_q$, exists if and only if there is a single $h\in\Hom_D(R,A)$ such that
\begin{equation}\label{eq:fixed}
 h(R_S)=A_S\quad(\varnothing\ne S\subseteq I),\qquad
 H^{q+1}(h_\bullet)\kappa_q=f_q\quad(0\le q<m).
\end{equation}
If the ambient extension is also given, fix any equivariant lift $\phi_0:F\to G$. A realization in this fixed extension exists if and only if there is an $h$ satisfying~\eqref{eq:fixed} and the additional condition
\[
 h-\phi_0|_R\in\im\bigl(\Hom_D(F,A)\to\Hom_D(R,A)\bigr).
\]
\end{theorem}

\begin{proof}
In any realization, send $e_{1ia},z_{1ib},e^*_{1c}$ respectively to preimages of $v_{ia}$ in $N_i$, to $a_{ib}$, and to preimages of $w_c$ in $G$, and extend equivariantly to obtain $\phi$. For $u\in N_i$, write $p(u)=\sum_a t_a v_{ia}$. Then
\[
 u-\sum_a t_a\phi(e_{1ia})\in A_i
      =\sum_b\Lambda\phi(z_{1ib}).
\]
All basis vectors assigned to $F_i$ map into $N_i$ by equivariance, and the preceding calculation gives the reverse inclusion. Thus $\phi(F_i)=N_i$, and Lemma~\ref{lem:relation} gives necessity.

Conversely, set
\begin{equation}\label{eq:pushout}
 G_h=(A\oplus F)/\{(-h(r),r):r\in R\},\quad
 p[(a,v)]=\varepsilon v,\quad \phi(v)=[(0,v)].
\end{equation}
The relation submodule has zero intersection with $A\oplus0$, and when $\varepsilon v=0$ we have $[(a,v)]=[(a+h(v),0)]$. Thus $\ker p=A$, and $p$ is surjective because $\varepsilon$ is. The finiteness of $A$ and $\bar G$ gives the required finiteness of $G_h$. Take $N_i=\phi(F_i)$ and apply~\eqref{eq:actual} to obtain the conclusion. With the ambient extension fixed, the lifts are precisely $\phi_0+t$ with $t\in\Hom_D(F,A)$, which gives the last condition.
\end{proof}

\begin{corollary}\label{cor:classified}
If $A_i=0$ for every $i$ and $\bar G=\sum_i\bar N_i$, we may take $F=\bigoplus_i\bar N_i$ directly, with $\varepsilon$ as the summation map. Then there is a one-to-one correspondence between the solutions to~\eqref{eq:fixed} for $h$ and the isomorphism classes of realizations. The isomorphisms here preserve each index and induce the identity on $A,\bar G$.
\end{corollary}
\begin{proof}
Each restriction $p|_{N_i}:N_i\to\bar N_i$ is an isomorphism. Set $\phi((v_i))=\sum_i(p|_{N_i})^{-1}(v_i)$. Then $h=\phi|_R$ is uniquely determined by the realization. The map
\[
 G_h\longrightarrow G,\qquad [(a,v)]\longmapsto a+\phi(v)
\]
is surjective because $\varepsilon$ is surjective, and $a+\phi(v)=0$ is equivalent to $v\in R$ and $a=-h(v)$. Hence it is an isomorphism carrying each indexed observation kernel to its counterpart and inducing the identity on $A$ and $\bar G$. Conversely, for the arrangement constructed by~\eqref{eq:pushout}, the unique lift sending each summand $\bar N_i$ into the corresponding $N_i$ restricts to the original $h$ on $R$.
\end{proof}

Temporarily replace the first set of equalities in~\eqref{eq:fixed} by inclusions and set
\[
 L=\{h\in\Hom_\Lambda(R,A):h(R_S)\subseteq A_S\ \text{for all }S\},
 \qquad
 \Phi(h)=\bigl(H^{q+1}(h_\bullet)\kappa_q\bigr)_q .
\]
Here $h_\bullet$ is the map of diagrams given by the facewise restrictions of $h$, and $\Phi$ takes values in $\prod_{0\le q<m}\Hom_\Lambda(H^q(\bar{\mathcal N}),H^{q+1}(C))$.
Write $H^p_{\mathrm{grp}}(\Delta,U)$ for group cohomology with coefficients in the $\Delta$-module $U$, and $\mathrm d_\Delta$ for the group cochain differential. The homomorphism groups carry the conjugation action. Let $Z=\ker\Phi$ and suppose that $f=(f_q)_q$ is invariant and that $\Phi(h_0)=f$. Then
\begin{equation}\label{eq:h1}
 c_\sigma=\sigma h_0-h_0\in Z,\qquad
 c_{\sigma\tau}=c_\sigma+\sigma c_\tau .
\end{equation}
Using $h_0+z$ with $z\in Z$ instead changes $c$ by the coboundary $\sigma z-z$. Thus $[c]\in H^1_{\mathrm{grp}}(\Delta,Z)$ vanishes if and only if there is an equivariant solution $h_*$. In that case, one must still check all the image equalities in $h_*+Z^\Delta$. Over the integers, $R$ is a free abelian group of finite rank and $A$ is finite, so the possible images of a basis can be enumerated. Enumeration is also possible over a finite field. Over an arbitrary field, the inclusion conditions and $\Phi(h)=f$ form a system of linear equations on the equivariant homomorphisms, and $\rank(h|_{R_S})=\dim A_S$ must also hold for each face.

\subsection{Extensions and surjections on four indices}

Let $\Lambda=k$ and assume that each index is fixed. Take an injective map of $D$-modules $j:V\to M$ and a $D$-module $B$. In $\bar G=M\oplus B\oplus V$, set
\[
 \bar N_1=\bar N_3=M\oplus0\oplus0,\qquad
 \bar N_2=0\oplus B\oplus V,\qquad
 \bar N_4=\{(jv,b,v):b\in B,\ v\in V\}.
\]
If $S$ contains either of the index pairs $13$ and $24$, set $A_S=A$; otherwise, set it to zero. Here and below, we write subsets of the index set as strings of digits.

\begin{proposition}\label{prop:four}
In the natural coordinates $H^1(\bar{\mathcal N})\simeq V$ and $H^2(C)\simeq A$, there is no realization if there is no equivariant surjection from $B$ onto $A$. Otherwise, the possible values of the connecting homomorphism $\delta_1$ in these coordinates are
\[
 \{\ell j:\ell\in\Hom_D(M,A),\ \ell(M)=A\}.
\]
\end{proposition}

\begin{proof}
At $(x,b,v)$, the four coarse quotient maps take the values $(b,v),x,(b,v),x-jv$.
The map from the constant diagram with value $\bar G$ to the quotient diagram $S\mapsto\bar G/\bar N_\Sigma(S)$ has kernel $\bar{\mathcal N}$. The zeroth cohomology of the quotient diagram is the module of pairwise compatible tuples of values, since its structure maps to the pairwise common quotients are the canonical quotient maps. As the constant diagram has no positive-degree cohomology, the long exact sequence identifies $H^1(\bar{\mathcal N})$ with this module modulo the joint image. After subtracting the element of the joint image uniquely determined by the first two entries, the third entry is zero and the fourth lies in $jV$. Conversely, every tuple $(0,0,0,jt)$ with $t\in V$ is pairwise compatible: for the pair $24$ its fourth value maps to zero in the common quotient, and for $14$ and $34$ the common quotients are zero. Thus these tuples give unique representatives of the classes, parametrized by $t\in V$.

Set $\mathcal B(S)=A/A_S$. The diagram can be nonzero only on the vertices and edges of the quadrilateral. Use
\[
 H^2(C)\xrightarrow{\partial^{-1}}H^1(\mathcal B)
 \xrightarrow{L}A,\qquad L[e]=e_{12}+e_{23}+e_{34}-e_{14}
\]
as the target coordinates, where $\partial:H^1(\mathcal B)\to H^2(C)$ is the connecting isomorphism for $0\to\mathcal A\to\underline A\to\mathcal B\to0$, using the vanishing of positive-degree cohomology of the constant diagram $\underline A$ with value $A$. The map $L$ is surjective, and if $L[e]=0$, then $e=d(0,e_{12},e_{12}+e_{23},e_{14})$.

Since $A_i=0$, each $p|_{N_i}$ is an isomorphism. Using $\bar N_1\oplus\bar N_2=\bar G$, the sum of the first two inverse maps gives an equivariant section of $p$. Using this section, write $G=A\oplus\bar G$. Every element of $N_1$ or $N_2$ has first coordinate zero, and
\[
 N_3=\{(\ell x,x,0,0):x\in M\},\qquad
 N_4=\{(b' b+cv,jv,b,v):b\in B,\ v\in V\},
\]
where $\ell,b',c$ are equivariant maps from $M,B,V$, respectively, to $A$. For the two diagonals we obtain $A\cap(N_1+N_3)=\ell(M)$ and $A\cap(N_2+N_4)=b'(B)$. The coarse kernels for any other pair intersect trivially, so $A\cap(N_i+N_j)=0$ for those pairs. Every face with at least three indices contains a diagonal, so the face equalities hold exactly when $\ell$ and $b'$ are surjective.

Take $g_1=g_2=g_3=0$ and $g_4=(0,jt,0,0)$. By coarse compatibility, the class of $g_i-g_j$ in $G/(N_i+N_j)$ lies in the kernel of the map to $\bar G/(\bar N_i+\bar N_j)$. Identify that kernel with $A/A_{ij}$ and denote the resulting element by $e_{ij}$. The identity
\[
 -g_4+(\ell jt,jt,0,0)=(\ell jt,0,0,0)
\]
gives $e_{34}=\ell jt$, and the other three edge values are zero. Lift $e$ to $A$ and denote the lift by $\widetilde e$. The cochain with components $g_j-g_i+\widetilde e_{ij}\in N_i+N_j$ lifts the coarse cocycle representing $t$. Its differential is $d\widetilde e$, so the connecting class is $[d\widetilde e]=\partial[e]$ and, in the target coordinate, $\delta_1(t)=L[e]=\ell jt$. Given the two surjections, set $c=0$ to obtain the inverse construction.
\end{proof}

For any injective map of $D$-modules $j_0:V\to M_0$, take $M=M_0\oplus A$, $j=(j_0,0)$, and $B=A$. For a $D$-linear map $f:V\to A$, the equality $\delta_1=f$ in the coordinates above is possible if and only if $f$ extends equivariantly along $j_0$. Restricting $\ell$ gives an extension $u$; conversely, take $\ell(x,a)=u(x)+a$. In particular, when $A=V$ and $f=1$, this is equivalent to $j_0$ having an equivariant left inverse.

\begin{example}\label{ex:fixed}
Over $k=\mathbf F_5$, let $\Delta=A_5$ permute the coordinates of $M_0=k^5$, take $j_0(1)=\mathbf1=(1,\ldots,1)$, and let $V=A=k$ be trivial. An invariant functional takes the same value $a\in k$ on every standard basis vector, since $A_5$ acts transitively on the coordinates. Its value on $\mathbf1$ is therefore $5a=0$. Thus only the zero map can be realized. For the equation $u(\mathbf1)=1$, the nonequivariant solution given by the first coordinate functional $e_1^*$ gives, via~\eqref{eq:h1}, the nonzero class
\[
 [\sigma\mapsto e_{\sigma(1)}^*-e_1^*]\in
 H^1_{\mathrm{grp}}(\Delta,\{u:u(\mathbf1)=0\}).
\]
For any finite group, if $\operatorname{char}k\mid|\Delta|$, the same conclusion follows by replacing the permutation representation above and $\mathbf1$ with the regular representation and the sum of all its basis vectors, respectively. If $|\Delta|$ is invertible in $k$, averaging any linear extension gives an equivariant extension of $f$.

Now take $k=\mathbf F_3$, let $\Delta=C_2$ act on $M=k^2$ by $(x,y)\mapsto(x,-y)$, give $V=B=A=k$ the trivial action, and set $j(t)=(t,0)$. Every equivariant functional has the form $\ell(x,y)=ax$, so the realizable scalars are exactly $1,2$. When $f=0$, the additive equations have a $\Delta$-fixed solution, but the only possible functional $\ell=0$ yields $A\cap(N_1+N_3)=0$.
\end{example}

\section{Reconstructing submodule arrangements from complexes}\label{sec:universal}

Let $P$ be a complex of $D$-modules concentrated in $[0,m]$. With the index set fixed, the following construction applies objectwise to diagrams of complexes. For each nonempty face $T$ of size $j+1$, take one copy of $P^j$. Write its elements as $E_T(u)$ using the increasing order on $T$, and extend this notation to other orderings by alternation. Let $R(P)$ be the direct sum of these copies modulo the relations
\begin{equation}\label{eq:rel}
 \sum_{\nu=0}^j(-1)^\nu E_{T_\nu}(u)=E_T(d_Pu),
 \qquad 1\le j\le m,\quad u\in P^{j-1}.
\end{equation}
Write $R_S(P)$ for the submodule spanned by the generators corresponding to $T\subseteq S$. Let $\mathcal R(P)$ be the diagram with value $R_S(P)$ on $S$ and inclusions as its structure maps. Set
\begin{equation}\label{eq:lambda}
 \sigma E_T(u)=E_{\sigma T}(\sigma u),\qquad
 \lambda_P^j:P^j\longrightarrow C^j(\mathcal R(P)),\quad
 \lambda_P^j(u)_T=E_T(u).
\end{equation}
The permuted indices are kept in their original order. Relation~\eqref{eq:rel} is preserved by the group action and is precisely the condition for $\lambda_P$ to be a cochain map.

\begin{lemma}[Face coordinates]\label{lem:coord}
For $o\in S$, the following map is an isomorphism of $\Lambda$-modules:
\begin{equation}\label{eq:normal}
 \bigoplus_{o\in T\subseteq S}P^{|T|-1}
 \xrightarrow{\sim}R_S(P),\qquad (u_T)_T\longmapsto\sum_T E_T(u_T).
\end{equation}
If $H^0P=0$, set $F_i=R(P)/R_{I\setminus\{i\}}(P)$. Then the natural map
\[
 \iota:R(P)\longrightarrow F=\bigoplus_{i\in I}F_i
\]
is injective, and $\iota^{-1}(F_S)=R_S(P)$.
\end{lemma}

\begin{proof}
Suppress $P$ from the notation and put $o$ first. For $o\notin T$, relation~\eqref{eq:rel} gives
\begin{equation}\label{eq:elim}
 E_T(u)=E_{oT}(d_Pu)+\sum_\nu(-1)^\nu E_{oT_\nu}(u).
\end{equation}
In the direct sum for $S=I$, write the coordinates as $[T;u]$. Send each generator containing $o$ to its own coordinate and use the right-hand side of~\eqref{eq:elim} for the remaining generators. For a relation not involving $o$, the image of the left-hand side is
\[
 \sum_\nu(-1)^\nu[oT_\nu;d_Pu]
 +\sum_{\nu<\mu}\bigl((-1)^{\nu+\mu-1}+(-1)^{\nu+\mu}\bigr)
 [o(T\setminus\{t_\nu,t_\mu\});u].
\]
The image of the right-hand side is the first term plus $[oT;d_P^2u]$, so the two images agree. Relations involving $o$ are precisely the elimination identities. For every face containing $o$, say $S$, the resulting inverse uses only coordinates in $S$, proving~\eqref{eq:normal}.

For a nonempty face $S$, choose $o\in S$ and take the intersection in the corresponding coordinates to obtain
\[
 \iota^{-1}(F_S)=\bigcap_{i\notin S}R_{I\setminus\{i\}}
 =\bigoplus_{o\in T\subseteq S}P^{|T|-1}=R_S.
\]
If $\iota(r)=0$, then $r\in R_{\{1\}}\cap R_{\{2\}}$ by the preimage formula for the two singleton faces, so $r=E_1(v)=E_2(u)$. It follows from
$E_2(u)=E_1(u)+E_{12}(d_Pu)$ that $v=u$ and $d_Pu=0$, hence $u=0$.
\end{proof}

\begin{lemma}[Natural quasi-isomorphism]\label{lem:qiso}
Equation~\eqref{eq:lambda} gives a natural equivariant quasi-isomorphism
$\lambda_P:P\to C^\bullet(\mathcal R(P))$ without assuming $H^0P=0$.
\end{lemma}

\begin{proof}
By~\eqref{eq:normal}, $P\mapsto R_S(P)$ preserves degreewise short exact sequences. Filtering the complex by brutal truncations, we need only treat the case $P=M[-l]$ with $0\le l\le m$.

Let $C_j(S;M)$ be the degree-$j$ augmented simplicial chain group of the simplex on $S$ with coefficients in $M$, with boundary map $\partial$. In this case, relation~\eqref{eq:rel} kills precisely the boundaries of $(l+1)$-chains. By~\eqref{eq:normal}, the quotient formed on $S$ embeds in the quotient formed on the full index set. The augmented chain complex of a simplex is exact, so
\[
 R_S(P)=C_l(S;M)/\partial C_{l+1}(S;M)
 \xrightarrow[\ \partial\ ]{\sim}
 \mathcal Y_l(S):=\partial C_l(S;M).
\]
Set $\mathcal E_j(S)=C_j(S;M)$. For $0\le j<l$, the short exact sequence
\[
 0\to\mathcal Y_{j+1}\to\mathcal E_j\to\mathcal Y_j\to0
\]
has middle term $\mathcal E_j=\bigoplus_{|L|=j+1}M^{(L)}$. Since $j+1\le m<n$, the contraction in Lemma~\ref{lem:relation} shows that $C^\bullet(\mathcal E_j)$ is acyclic. Starting from $\mathcal Y_0=\underline M$ and iterating the connecting isomorphisms gives
\[
 H^a(\mathcal Y_l)=
 \begin{cases}M,&a=l,\\0,&a\ne l.\end{cases}
\]
At each step, lift $\partial(u[T])$ to $u[T]$ and evaluate the cochain differential on $U$ to obtain
$\sum_\nu(-1)^\nu u[U_\nu]=\partial(u[U])$. Thus the resulting isomorphism is induced by $\lambda_P$. Applying the long exact sequences successively along the filtration gives the general case. A cochain map $b:P\to P'$ preserves the relations under the assignment $E_T(u)\mapsto E_T(bu)$, which also proves naturality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rebuild}]
Given a realization, take independent copies $F_i=N_i$, set $F_* = G$, let $\phi$ be the summation map, and set $\varepsilon=p\phi$. By Lemma~\ref{lem:relation}, taking
\[
 P=C^\bullet(\mathcal R),\qquad a=C^\bullet(h_\bullet),\qquad
 \eta_q=\kappa_q\theta_q
\]
gives~\eqref{eq:cohom}. We also have
\[
 H^m(\mathcal N)=N_\Sigma(I)\Big/\sum_{i\in I}N_\Sigma(I\setminus\{i\})=0,
\]
so $\delta_{m-1}$ is surjective.

Conversely, assume that $f_{m-1}$ is surjective and that~\eqref{eq:cohom} holds for $P,a$. Then take from Lemma~\ref{lem:coord} the modules $R=R(P)$ and $F_i$. Define $h:R\to A$ on the generators by
\begin{equation}\label{eq:read}
 h(E_T(u))=(a^{|T|-1}u)_T .
\end{equation}
The images of the two sides of~\eqref{eq:rel} are $(d_Ca(u))_T$ and $(ad_P(u))_T$, respectively. Thus $h$ is well defined and equivariant, $h(R_S)\subseteq A_S$, and $C^\bullet(h_\bullet)\lambda_P=a$.

To obtain equality for the images on all proper faces, set
\[
 \widehat R_S=R_S\oplus
 \bigoplus_{\varnothing\ne T\subseteq S,\ T\ne I} A_T,\qquad
 \widehat F_i=F_i\oplus\bigoplus_{i\in T\subsetneq I} A_T .
\]
Define $\widehat\iota:\widehat R=\widehat R_I\to\widehat F=\bigoplus_{i\in I}\widehat F_i$ by using $\iota$ on $R$ and embedding each summand $A_T$ diagonally into the new coordinates indexed by $T$ in the $\widehat F_i$ for $i\in T$. Define $\widehat h:\widehat R\to A$ by $\widehat h(r,(b_T))=h(r)+\sum_T b_T$. On the new summands, $\sigma$ sends an element $b$ in the copy of $A_T$ to $\sigma b$ in the corresponding copy of $A_{\sigma T}$, and sends its coordinate in $\widehat F_i$ to the coordinate in $\widehat F_{\sigma i}$. Since each nonzero $b_T$ has support exactly $T$ and these coordinates are independent,
\[
 \widehat\iota^{-1}(\widehat F_S)=\widehat R_S,\qquad
 \widehat h(\widehat R_S)=A_S\quad(S\ne I).
\]
The added diagrams are all of the form $A_T^{(T)}$, so $\widehat\lambda=(\lambda_P,0)$ is still a quasi-isomorphism.

Let $J=\sum_{i\in I}A_{I\setminus\{i\}}$. We already have $J\subseteq\widehat h(\widehat R)$. Since $H^m(C)=A_I/J$ and $H^m(a)$ is surjective, for every $b\in A_I$ we can choose $u\in P^m$ such that
\[
 b-\widehat h(E_I(u))=b-(a^mu)_I\in J.
\]
Since $J\subseteq\widehat h(\widehat R)$, this gives $\widehat h(\widehat R)=A_I$. Use $\widehat\iota$ to identify $\widehat R$ with its image, set $\bar G=\widehat F/\widehat R$, use~\eqref{eq:pushout} to construct $G$, and take $N_i=\phi(\widehat F_i)$. Then
\[
 A\cap N_\Sigma(S)=\phi(\widehat F_S\cap\widehat R)=A_S,\qquad
 \theta_q=\kappa_q^{-1}H^{q+1}(\widehat\lambda)\eta_q .
\]
By~\eqref{eq:actual} and~\eqref{eq:read},
$\delta_q\theta_q=H^{q+1}(a)\eta_q=f_q$. The entire construction uses only finite direct sums, submodules, and quotients, so it satisfies the finiteness requirements.
\end{proof}

\begin{corollary}\label{cor:target}
Any complex $P$ as above concentrated in $[0,m]$ is, up to equivariant quasi-isomorphism, the cochain complex of an increasing diagram of submodules. If $\Lambda=k$ and $|\Delta|$ is invertible in $k$, then Theorem~\ref{thm:rebuild} requires only surjectivity in the highest degree.
\end{corollary}

\begin{proof}
For the first assertion, take $A=R(P)$ and $A_S=R_S(P)$ and apply Lemma~\ref{lem:qiso}. For the second, take $P=\bigoplus_q V_q[-q-1]$ and lift each $f_q$ along $Z^{q+1}C\twoheadrightarrow H^{q+1}C$, where $Z^jC=\ker(d_C:C^j\to C^{j+1})$, and average the lift over $\Delta$ to make it equivariant. These lifts define $a$.
\end{proof}

\section{Successive lifting and the mapping cone spectral sequence}\label{sec:spec}

We work in the bounded derived category of finitely generated $D$-modules and denote its morphism groups by $[U,V]$. Since $\Delta$ is finite, $D$ is left Noetherian, so we can take bounded-above projective resolutions with finitely generated terms. We use the standard truncations $\tau_{\le t}$ and $\tau_{\ge t}$ and the convention
\[
 \Cone(a)^i=C^i\oplus L^{i+1},\qquad
 d(c,l)=(d_Cc+a(l),-d_Ll)\quad(a:L\to C).
\]
For conventions on derived categories and filtered complexes, see~\cite[Chapters~5 and~10]{Wei}.

\begin{lemma}\label{lem:finite}
The condition on complexes in Theorem~\ref{thm:rebuild} is equivalent to the existence of a derived morphism $P\to C$ with $H^iP=0$ outside $[1,m]$ and with the induced cohomology maps satisfying~\eqref{eq:cohom} under the specified isomorphisms $\eta_q$.
\end{lemma}

\begin{proof}
It suffices to obtain a finite cochain model from the derived morphism. Replace $P$ by a bounded-above projective complex with finitely generated terms and choose a cochain representative of the map to $C$. Apply $\tau_{\le m}$ first and then $\tau_{\ge0}$. Since $C^{-1}=0$, the map in degree zero factors through the quotient by the image of the differential from the preceding degree, giving $b:B\to C$. This suffices over a field.

In the integer case, $B_{\mathbb Q}=B\otimes_{\mathbb Z}\mathbb Q$ is exact because the cohomology groups of $B$ are finite and tensoring with $\mathbb Q$ is exact. By semisimplicity for finite groups over the rationals, choose invariant complements successively:
\[
 B^i_{\mathbb Q}=\ker d^i_{\mathbb Q}\oplus U^i,\qquad
 d^i_{\mathbb Q}:U^i\xrightarrow{\sim}\ker d^{i+1}_{\mathbb Q}.
\]
Choose a positive integer $N$ that annihilates the torsion subgroups of all $B^i$ and also annihilates all $C^i$. Embed $NB^i$ in $B^i_{\mathbb Q}$ and set
\[
 M^i=NB^i\cap U^i,\qquad J^i=M^i\oplus dM^{i-1}.
\]
$M^i$ spans $U^i$, so $J^i$ has finite index in $B^i$. The differential $d$ maps the first summand isomorphically onto the second summand in the next degree, so $J$ is exact. Since $b(J)=0$, the map $b$ descends to $B/J\to C$. The quotient map $B\to B/J$ is a quasi-isomorphism because $J$ is exact, and $B/J$ has finite terms.
\end{proof}

Given $a:L\to C$ with $H^iL=0$ unless $1\le i<t$, set $Y=\Cone(a)$ and let $\iota:C\to Y$ be the natural map. Then
\[
 H^t(\iota): H^t C\xrightarrow{\sim} H^t Y,\qquad
 H^rY=0\quad(r<0).
\]
For $W=V_{t-1}$, take a projective resolution $Q_\bullet\to W$. Filtering the total complex of $\Hom_D(Q_p,Y^r)$ by columns gives
\begin{equation}\label{eq:ss}
 E_2^{p,r}=\Ext_D^p(W,H^rY)\ \Longrightarrow\
 [W,Y[p+r]],\qquad d_l:E_l^{p,r}\to E_l^{p+l,r-l+1}.
\end{equation}
We may use a representative of $Y$ concentrated in nonnegative degrees. Taking vertical cohomology first gives $\Hom_D(Q_p,H^rY)$, and taking horizontal cohomology then gives the displayed spectral sequence. The filtration is finite in each total degree.

\begin{theorem}[Successive lifting]\label{thm:spec}
Simultaneous realization in Theorem~\ref{thm:rebuild} is equivalent to surjectivity of $f_{m-1}$ together with the existence of the following compatible choices. Start with $P_0=0$ and $a_0=0$, and for each $1\le t\le m$ in order take $L=P_{t-1}$ and $a=a_{t-1}$. Require that
\[
 g_t=H^t(\iota) f_{t-1}\in E_2^{0,t}
\]
be a permanent cycle in~\eqref{eq:ss}. At each step, choose a morphism inducing $g_t$, say $b:W[-t]\to Y$, and use it to define $P_t$ and $a_t:P_t\to C$. If we use the complex $Q(t)^{t-p}=Q_p$ with differential $\partial_p$ to represent $W[-t]$ and write a cochain representative as $b=(u,v):Q(t)\to Y$, with $u^i:Q(t)^i\to C^i$ and $v^i:Q(t)^i\to L^{i+1}$, we may take the following graded direct sum with its indicated differential
\begin{equation}\label{eq:attach}
 P_t=L\oplus Q(t),\quad
 d_{P_t}=\begin{pmatrix}d_L&-v\\0&d_{Q(t)}\end{pmatrix},
 \qquad a_t(l,x)=a(l)+u(x).
\end{equation}
At each step it suffices to check $d_2,\ldots,d_{t+1}$ in order. The subsequent spectral sequences use the chosen $a_t$.
\end{theorem}

\begin{proof}
The image of the edge map $[W[-t],Y]\to\Hom_D(W,H^tY)$ associated with the filtration is $E_\infty^{0,t}$. There are no incoming differentials in column zero, and when $l>t+1$ the target of the outgoing differential is zero. Explicitly, a lift is represented by a family $b_p:Q_p\to Y^{t-p}$ satisfying
\begin{equation}\label{eq:stair}
 [b_0]=g_t\circ(Q_0\to W),\quad d_Yb_0=0,\quad
 d_Y b_p=b_{p-1}\partial_p\quad(p\ge1).
\end{equation}
Once the equations have been solved through column $l-1$, the class of the next term $b_{l-1}\partial_l$ in the corresponding quotient gives $d_l$, with the signs in each column chosen according to~\eqref{eq:stair}. Thus this page already accounts for the possible adjustments in the preceding columns.

From $d_Y b=b d_{Q(t)}$ we obtain
\[
 d_Lv+vd_{Q(t)}=0,\qquad d_Cu+a v=ud_{Q(t)}.
\]
Thus the differential in~\eqref{eq:attach} squares to zero and $a_t$ is a cochain map. The short exact sequence $0\to L\to P_t\to Q(t)\to0$ identifies $H^i(P_t)$ with $H^iL$ via inclusion for $i<t$ and with $W$ via projection for $i=t$, and gives $H^i(P_t)=0$ for $i>t$. The difference between the maps $\iota a_t$ and $b\operatorname{pr}_{Q(t)}$ is a homotopy boundary, given explicitly by
\[
 (d_Y H+H d_{P_t})(l,x)=(a(l),-v(x)),
 \qquad H(l,x)=(0,l).
\]
Thus $H^t(a_t)=f_{t-1}$. Repeated application of Lemma~\ref{lem:finite} proves sufficiency.

Conversely, given a derived morphism $P\to C$, take $P_t=\tau_{\le t}P$ and let $a_t$ be the restriction. The truncation and cone triangles admit the following comparison:
\[
\begin{array}{ccccc}
 P_{t-1}&\longrightarrow&P_t&\longrightarrow&W[-t]\\
 \Vert&&\downarrow a_t&&\downarrow b\\
 P_{t-1}&\xrightarrow{a_{t-1}}&C&\xrightarrow{\iota}&Y .
\end{array}
\]
To verify that~\eqref{eq:attach} recovers the original comparison at each step, use $Q(t)$ to represent the quotient term and express the triangle using a cone that splits degreewise. Specifically, if $L\to P_t$ is represented by a cochain map $i$, choose a quasi-isomorphism
$Q(t)\to\Cone(i)$ inducing the specified isomorphism $W\xrightarrow{\sim}H^t(\Cone(i))$, and write it as $(w,v)$. The cochain map $(w,v)$ satisfies $d_{P_t}w+i v=wd_{Q(t)}$. Hence $(l,x)\mapsto i(l)+w(x)$ is a cochain map from the complex in~\eqref{eq:attach} to the original $P_t$. It is a quasi-isomorphism because it induces isomorphisms in lower degrees and on the quotient term. Take $a=a_t i$ and $u=a_t w$ to obtain the required $b$. At each step the maps can be represented using the projective models above. For a comparison between $a:L\to C$ and $a':L'\to C$ with source map $i:L\to L'$, suppose that a degree-minus-one map $H:L\to C$ satisfies $a-a'i=d_CH+Hd_L$. Then
\[
 \Cone(a)\to\Cone(a'),\qquad(c,l)\mapsto(c+Hl,i l)
\]
is a cochain map that is the identity on $C$, and it is a quasi-isomorphism whenever $i$ is. Thus changing the model for the same derived morphism does not affect the existence of subsequent lifts.
\end{proof}

At step $t\ge2$, let $\rho:H^{t-1}C\twoheadrightarrow\coker f_{t-2}$ be the quotient map. The exact sequence of the cone and naturality of the spectral sequence give
\[
 H^{t-1}Y=\coker f_{t-2},\qquad
 d_2^Y(g_t)=\rho_*d_2^C(f_{t-1}).
\]
In general, $\ker\rho_*$ cannot be identified with the image of $(f_{t-2})_*$. In the factorization $V_{t-2}\twoheadrightarrow\im f_{t-2}\hookrightarrow H^{t-1}C$, the first surjection need not remain surjective under $\Ext^2_D(W,-)$. The exact sequence
\[
 H^{t-2}C\longrightarrow H^{t-2}Y\longrightarrow V_{t-2}
   \xrightarrow{f_{t-2}}H^{t-1}C
\]
shows that $\ker f_{t-2}$ still enters into the tests in lower degrees.

If only $V_{t-1}$ is nonzero, it suffices to check the permanent-cycle condition for $Y=C$ and surjectivity in the highest degree. If every $V_q$ has projective dimension at most one, then column two and all columns to its right in~\eqref{eq:ss} vanish, so surjectivity in the highest degree suffices.

\subsection{The secondary obstruction and its naturality}

Over a field, $\Ext^p_D(W,M)=H^p_{\mathrm{grp}}(\Delta,\Hom_k(W,M))$. Given a $D$-linear map $f:W\to H^tC$, choose a $k$-linear representative $y:W\to Z^tC$. Since $f$ is equivariant, $(\mathrm d_\Delta y)_\sigma$ takes values in the coboundary module $B^tC=\im(d_C:C^{t-1}\to C^t)$, so we can choose a $k$-linear map $x_\sigma:W\to C^{t-1}$ such that
\[
 d_C x_\sigma=(\mathrm d_\Delta y)_\sigma=\sigma y-y.
\]
Using the group cochains associated with the bar resolution,~\eqref{eq:stair} gives
\begin{equation}\label{eq:d2}
 d_2^{W,C}(f)=
 \bigl[(\sigma,\tau)\mapsto
       [\sigma x_\tau-x_{\sigma\tau}+x_\sigma]\bigr].
\end{equation}
Each value inside the inner brackets lies in $Z^{t-1}C$ because $d_C$ commutes with $\mathrm d_\Delta$ and $\mathrm d_\Delta^2=0$. After passing to $H^{t-1}C$, the resulting group $2$-cochain is a cocycle, again by $\mathrm d_\Delta^2=0$. If $y'=y+dz$, then
$x'_\sigma=x_\sigma+\sigma z-z+w_\sigma$, with $dw_\sigma=0$, so the group $2$-cocycle changes by the coboundary of the group $1$-cochain $\sigma\mapsto[w_\sigma]$, leaving its cohomology class unchanged. For a cochain map $a:P\to C$, using $ay,ax_\sigma$ as representatives gives
\[
 d_2^{W,C}(H^t(a)u)=H^{t-1}(a)_*\,d_2^{W,P}(u).
\]
By~\eqref{eq:cohom}, $d_2^{V_q,C}(f_q)$ must lie in the image of $(f_{q-1})_*$, with the convention that $f_{-1}=0$.

\begin{example}\label{ex:d2}
Take $k=\mathbf F_2$ and $\Delta=\langle\sigma\rangle=C_2$, with three fixed indices. Set $D=k[\epsilon]/(\epsilon^2)$, $\epsilon=\sigma-1$, and $A=De\oplus Df$. Take
\[
 A_i=A_{23}=0,\qquad A_{12}=De,\quad
 A_{13}=D(e+\epsilon f),\quad A_{123}=A .
\]
Write $U=D^2$. Then $C$ has only the following two terms:
\[
 U\xrightarrow{d} A,\qquad d(x,y)=(x+y)e+\epsilon y f,\qquad
 H^1C=k(\epsilon,\epsilon),\quad H^2C=k[f].
\]
Since $\epsilon f=d(1,1)$, multiplying once more by $\epsilon$ in the periodic resolution gives $(\epsilon,\epsilon)$, so $d_2([f])\ne0$. Thus the identity in the highest degree cannot be realized when $V_0=0$. If $V_0=V_1=k$ and both maps are identities, we may take $P=C$ and $a=1$. Set $z=(\epsilon,\epsilon)$. In the successive construction, first use $k[-1]\to C$ to send $1$ to $z$. The cone at the second step is then
\[
 k\xrightarrow{1\mapsto z}D^2\xrightarrow{d}D^2 .
\]
In~\eqref{eq:stair} we may take $b_0(1)=f,\ b_1(1)=(1,1),\ b_2(1)=1$. Since $\epsilon$ acts trivially on $k$, we have $b_2\partial_3=0$, and all remaining components may be taken to be zero.

In this case the relation module in~\eqref{eq:normal} is $U\oplus U\oplus A$. The three edge embeddings are $(u,0,0),(0,v,0),(w,w,dw)$, and the cochain differential is
\[
 U^3\longrightarrow U^2\oplus A,\qquad
 (u,v,w)\longmapsto(u+w,v+w,dw).
\]
The kernel consists of $(w,w,w)$ with $w\in\ker d$, and every cokernel class has a representative $(0,0,a)$ with $a\in A$, and two such representatives give the same class exactly when their third coordinates differ by an element of $dU$. On these representatives, the cohomology maps induced by~\eqref{eq:read} send $(w,w,w)$ to $w$ and the class of $(0,0,a)$ to $[a]$, so both identity maps are indeed realized simultaneously.
\end{example}

\section{Compatibility conditions for iterated extensions}\label{sec:matrix}

We retain the notation of~\eqref{eq:relative} and also allow $d=1$ in this section. We always impose the separate requirement that $f_{m-1}$ be surjective. By Lemma~\ref{lem:finite}, the remaining conditions are equivalent to the existence of an object $P'$ with specified identifications $H^iP'\cong X_i$ for $0\le i\le d$ and no cohomology in other degrees, together with a derived morphism $P'\to T$ inducing each $\varphi_i$ under these identifications. Set
\[
 U_i=X_i[-i],\qquad W_i=Y_i[-i],\qquad
 [U_j,W_i[l]]=\Ext_D^{j-i+l}(X_j,Y_i).
\]
Shifts of maps are omitted when there is no ambiguity.

\subsection{Upper-triangular differentials and comparison maps}

For $U_i,W_i$, choose bounded-above projective resolutions $Q_i,R_i$. For a homogeneous map, set
$\nabla u=d_{\rm tar}u-(-1)^{|u|}u d_{\rm src}$.
By successively taking cones in the truncation triangles for $\tau_{\le j}T$, we obtain a projective model of $T$ of the form
$(\bigoplus_i R_i,d_R+q)$, where $q$ is a strictly upper-triangular matrix of degree one. At step $j$, the map from $R_j$ to the shift of the complex already constructed admits a cochain representative, whose components give the new column. Fix such a model. This presentation is the upper-triangular case of a twisted complex; see~\cite[Section~3.2]{Aur}.

\begin{proposition}\label{prop:matrix}
Fix, as a representative of $\varphi_i$, a closed degree-zero map $\Phi_i:Q_i\to R_i$. The desired derived morphism exists if and only if there are degree-one maps $p_{ij}:Q_j\to Q_i$ and degree-zero maps $F_{ij}:Q_j\to R_i$, $i<j$, such that
\begin{align}
 \nabla p_{ij}&=-\sum_{i<l<j}p_{il}p_{lj},\label{eq:mc}\\
 \nabla F_{ij}&=\Phi_i p_{ij}-q_{ij}\Phi_j+
 \sum_{i<l<j}(F_{il}p_{lj}-q_{il}F_{lj}).\label{eq:compare}
\end{align}
The same choice must be used for a component wherever it appears in different equations.
\end{proposition}

\begin{proof}
Form the strictly upper-triangular matrix $p$ from the $p_{ij}$ and the upper-triangular matrix $F$ from the $F_{ij}$ with $F_{ii}=\Phi_i$, taking all entries below the diagonal to be zero. The two sets of equations are equivalent to $(d_Q+p)^2=0$ and $(d_R+q)F=F(d_Q+p)$, respectively. Filter by the initial partial direct sums. When summand $j$ is added, the quotient complex has cohomology only in degree $j$, while the preceding partial sum has cohomology concentrated in $[0,j-1]$. The long exact sequence gives the required cohomology and diagonal maps.

Conversely, successively take cones for $P'$ as well to obtain the differential $d_Q+p$. Represent the given morphism by a cochain map $F$ between the projective complexes. Eliminate the lower-triangular components in decreasing order of $i-j$. If $i-j>0$ and all components with larger differences vanish, then
\[
 \nabla F_{ij}=\sum_{l<j}F_{il}p_{lj}-\sum_{l>i}q_{il}F_{lj}=0,
 \qquad [U_j,W_i]=0 .
\]
Choose a matrix $H$ of degree minus one, supported only at this position, such that $\nabla H_{ij}=F_{ij}$. Replace $F$ by
$F-(d_R+q)H-H(d_Q+p)$; all other changes occur at positions with smaller differences. After the lower-triangular components have been eliminated, the diagonal entries represent $\varphi_i$, and the same calculation allows us to replace them by $\Phi_i$.
\end{proof}

When solving in order of increasing distance $j-i$, the right-hand side of~\eqref{eq:mc} is a closed map. Indeed, after substituting the equations for shorter distances, each triple product appears twice with opposite signs. After solving for $p$ at the current distance, set $F_{ij}=0$ for the components not yet determined, and put $D_T=d_R+q$, $D_P=d_Q+p$, and $E=D_TF-FD_P$. From
\[
 D_TE+ED_P=D_T^2F-FD_P^2
\]
we take the $(i,j)$ component. At position $(i,j)$, the right-hand side vanishes, as do all terms on the left involving components of $E$ at shorter distances. Thus $\nabla E_{ij}=0$, so the right-hand side of~\eqref{eq:compare} is closed. The two types of obstructions lie, respectively, in
\[
 \Ext_D^{j-i+2}(X_j,X_i),\qquad
 \Ext_D^{j-i+1}(X_j,Y_i).
\]

\subsection{Three consecutive degrees}

Assume $d=2$. Set $M=\tau_{\le1}T$ and write the target truncation triangles as
\[
 W_0\xrightarrow{j}M\xrightarrow{q}W_1\xrightarrow{\alpha} W_0[1],
 \qquad M\to T\to W_2\xrightarrow{\mu}M[1],
 \qquad \beta=q[1]\mu .
\]
For a candidate $a\in[U_1,U_0[1]]$, take the triangle
$U_0\xrightarrow{i}L\xrightarrow{p}U_1\xrightarrow{a}U_0[1]$.
With only two degrees, the criterion is that there exist $a$ such that $\varphi_0[1]a=\alpha\varphi_1$. Necessity follows from the commutative square at the connecting arrows; conversely, rotate the triangles to complete that square to a morphism of triangles.

\begin{theorem}\label{thm:triple}
A comparison in three degrees exists if and only if there exist $a\in\Ext_D^2(X_1,X_0)$ and $b\in\Ext_D^2(X_2,X_1)$ such that
\begin{equation}\label{eq:adj}
 \varphi_0[1]a=\alpha\varphi_1,\qquad
 \varphi_1[1]b=\beta\varphi_2,\qquad a[1]b=0
\end{equation}
and the following coset is zero. Choose $u:L\to M$, $\lambda:U_2\to L[1]$, and $z:U_2\to W_0[1]$ satisfying
\begin{equation}\label{eq:defz}
 \begin{aligned}
 ui&=j\varphi_0,\qquad qu=\varphi_1p,\qquad p[1]\lambda=b,\\
 j[1]z&=\mu\varphi_2-u[1]\lambda .
 \end{aligned}
\end{equation}
Then the required coset is $z+J_b\in\Ext_D^3(X_2,Y_0)/J_b$, where
\begin{equation}\label{eq:indet}
 J_b=\alpha\Ext_D^1(X_2,Y_1)
 +(\varphi_0)_*\Ext_D^3(X_2,X_0)
 +\Ext_D^1(X_1,Y_0)b .
\end{equation}
\end{theorem}

\begin{proof}
The first adjacent equation allows us to complete the comparison of triangles to obtain $u$. By $a[1]b=0$, applying $[U_2,-]$ to the source triangle gives a choice of $\lambda$. Since
\[
 q[1](\mu\varphi_2-u[1]\lambda)
 =\beta\varphi_2-\varphi_1[1]b=0,
\]
we can choose $z$. For fixed $u,\lambda$, any two choices of $z$ differ by $\alpha r$ with $r\in[U_2,W_1]$. Any two choices of $\lambda$ differ by $i[1]w$ with $w\in[U_2,U_0[1]]$.

If $u'$ is another comparison, then $(u'-u)i=0$ gives a factorization $u'-u=tp$ with $t:U_1\to M$. Since $qtp=0$ and $[U_0[1],W_1]=0$, we have $qt=0$, so $t=jv$ with $v\in[U_1,W_0]$. Conversely, every $u+jvp$ is a valid comparison. Since $pi=0$, the cross term vanishes when both choices are changed, and the possible values of $z$ are exactly
\[
 z+\alpha r-\varphi_0[1]w-v[1]b.
\]
Different choices of $L$ can be compared by an isomorphism of triangles that is the identity at both ends. Transporting $u,\lambda$ along this isomorphism leaves the composite unchanged. Thus \eqref{eq:indet} gives exactly the indeterminacy for fixed $a,b$.

Truncating any solution gives the above data with $z=0$. Conversely, if the coset is zero, we can adjust the choices so that $u[1]\lambda=\mu\varphi_2$. Complete $\lambda$ to a triangle $L\to P'\to U_2\to L[1]$, then complete the comparison of triangles. This realizes all the $\varphi_i$ by a map $P'\to T$.
\end{proof}

In the model of Proposition~\ref{prop:matrix}, use $a,b,c$ for the source components in positions $01,12,02$ and $\alpha,\beta,\gamma$ for the corresponding target components. Set $F_{01}=v,F_{12}=t,F_{02}=r$. Then
\begin{equation}\label{eq:massey}
\begin{aligned}
 \nabla c&=-ab,& \nabla\gamma&=-\alpha\beta,\\
 \nabla v&=\Phi_0 a-\alpha\Phi_1,&
 \nabla t&=\Phi_1 b-\beta\Phi_2,\\
 \nabla r&=\Phi_0 c+vb-\alpha t-\gamma\Phi_2 .
\end{aligned}
\end{equation}
The last equation agrees with the vanishing condition in~\eqref{eq:defz}. Use the lift-then-differentiate sign for the connecting arrows. In the cone on an inclusion, this is the negative of the projection to the shifted subcomplex, so the final arrows are represented by the upper-triangular differential components. Adding the differential of $(0,t)$ to the difference in the comparison gives
\[
 \binom{\gamma\Phi_2-\Phi_0 c-vb}{\beta\Phi_2-\Phi_1 b}
   +\binom{\alpha t}{\nabla t}
 =\binom{\gamma\Phi_2-\Phi_0 c-vb+\alpha t}{0}.
\]
When $X_0=X_1=0$, the first obstruction to lifting $\varphi_2$, namely its $d_2$ differential, vanishes exactly when $\beta\varphi_2=0$. In the relative grading of~\eqref{eq:ss}, the only differential entering $E_2^{3,0}$ comes from $E_2^{1,1}$, and its image is $\alpha\Ext_D^1(X_2,Y_1)$, because the obstruction to lifting along $M\to W_1$ a map $r:U_2\to W_1$ is exactly $\alpha r$. Thus $E_3^{3,0}$ is the quotient group corresponding to~\eqref{eq:indet}.

When $a=\beta=c=\gamma=\Phi_0=\Phi_2=0$, using $-v,t$ as the two preimages, we obtain a representative of the triple Massey product $\langle\alpha,\Phi_1,b\rangle$ given by $-vb+\alpha t$. For these fixed adjacent extension classes and the stated target model, the remaining comparison condition is precisely that the product contain zero; see~\cite{May}.

\begin{example}[A nonzero product in degree four]\label{ex:fourth}
Take $k=\mathbf F_2$, $\Delta=C_2\times C_2$, and $D=k[u,v]/(u^2,v^2)$. The tensor product of the two periodic resolutions gives a free resolution of the trivial module. For a coefficient module $Q$, the cochain differential is
\[
 (z_0,\ldots,z_l)\longmapsto
 (uz_0,vz_0+uz_1,\ldots,vz_{l-1}+uz_l,vz_l).
\]
With trivial coefficients, the differential is zero. Let $x$ be the degree-one class of the first factor. The chain map lowering degree by one in that factor gives a lift of $x$, so $x^r=(1,0,\ldots,0)$.

Choose a basis of $Q$ consisting of $e_i,c_i$ with $0\le i\le3$, and set
\[
 ue_i=c_i,\quad ve_i=c_{i+1},\quad c_4=0,\qquad
 uc_i=vc_i=0,\qquad j_0:k\to Q,\quad 1\mapsto c_0 .
\]
If $(a c_0,b c_0,c c_0)=d(z_0,z_1)$, then the first two components give $z_0\equiv a e_0$ and $z_1\equiv b e_0+a e_1$ modulo $\langle c_i\rangle$. The last component requires $b c_1+a c_2=c c_0$, so $a=b=c=0$. Thus $(j_0)_*$ is injective in degree two, whereas
\[
 d(e_0,e_1,e_2,e_3)=(c_0,0,0,0,0)
\]
gives $(j_0)_*x^4=0$. Take
\[
 Y_0=Q,\quad Y_1=Y_2=k,\qquad \alpha=(j_0)_*x^2,\quad \beta=x^2 .
\]
Since $\alpha\beta=0$, exactness gives a lift $\mu:W_2\to M[1]$ of $\beta$ along $q[1]$, and completing $\mu$ to a triangle constructs $T$. Take $X_i=k$ for every index and set $(\varphi_0,\varphi_1,\varphi_2)=(j_0,1,1)$. The two adjacent equations force $a=b=x^2$, contradicting $ab=x^4\ne0$. By Corollary~\ref{cor:target}, four fixed indices and a finite model of $T[-1]$ give an actual diagram of submodules.
\end{example}

For four consecutive degrees, write the adjacent components as $a=p_{01},b=p_{12},c=p_{23}$. The final set of equations is
\[
 \begin{aligned}
 \nabla p_{03}&=-a p_{13}-p_{02}c,\\
 \nabla F_{03}&=\Phi_0p_{03}+F_{01}p_{13}+F_{02}c
              -q_{01}F_{13}-q_{02}F_{23}-q_{03}\Phi_3 .
 \end{aligned}
\]
In testing whether the right-hand side of the first equation is a coboundary, one may vary the choices of primitives $p_{02},p_{13}$ for the preceding equations. But replacing $p_{02}$ by $p_{02}+z$ adds a term to the right-hand side of~\eqref{eq:compare} in position $02$, namely $\Phi_0z$, so the comparison equations already solved must remain satisfied.

\begin{example}[A common choice for four nonzero degrees]\label{ex:c3}
Let $k=\mathbf F_3$ and $D=k[C_3]=k[\eta]/(\eta^3)$. The resolution $B^{-l}=D$ of the trivial module has, for $l>0$, differential $\partial_l=\eta$ in odd degrees and $\eta^2$ in even degrees. Define the degree-one maps $u,h$ and the degree-two map $z$ by the following components: $u_l,h_l:B^{-l}\to B^{1-l}$ for $l\ge1$ and $z_l:B^{-l}\to B^{2-l}$ for $l\ge2$. Take all out-of-range components to be zero.
\[
\begin{array}{c|cc}
 &l\text{ odd}&l\text{ even}\\ \hline
 u_l&1&-\eta\\
 h_l&0&-1\\
 z_l\ (l\ge2)&1&1
\end{array}
\]
Substitution into $(\nabla u)_l=\partial_{l-1}u_l+u_{l-1}\partial_l$ gives
\[
 \nabla u=\nabla z=0,\qquad (u^2)_l=-\eta=(\nabla h)_l\ (l\ge2),
 \qquad hu+uh=-z.
\]
$z$ commutes with $u,h$. In each degree, $\Ext_D^l(k,k)$ is one-dimensional, and $z^r$ followed by the augmentation on the $2r$ term is nonzero. In each of the degrees $0,2,4,6$, place one copy of $k$, and prescribe the extension between each pair of consecutive nonzero positions to be $[w]$, where $w=uz$. Then
\[
 w^2=\nabla(hz^2),\qquad (hz^2)w+w(hz^2)=-z^4 .
\]
Thus the modules at any three consecutive nonzero positions can be glued with the prescribed extensions, but the final equation for all four positions has a nonzero obstruction in degree eight. Its indeterminacy is $[w]\Ext_D^5(k,k)+\Ext_D^5(k,k)[w]$, coming from the two choices of primitive. This vanishes because $\Ext_D^5(k,k)$ is generated by $[uz^2]$, $z$ commutes with $u$, and $[u]^2=0$. This conclusion concerns the prescribed extensions above; if only the four modules are specified, one can take a split complex.
\end{example}

\section{Rank criterion for the group of order two in characteristic two}\label{sec:rank}

In this section, we assume $\operatorname{char} k=2$ and $\Delta=C_2$ and take all $X_i,Y_i$ to be finite-dimensional trivial modules. With $\sigma$ denoting the generator of $C_2$, set $\epsilon=\sigma-1\in D$. Since $\ker(\epsilon:D\to D)=\epsilon D$, using multiplication by $\epsilon$ for every differential gives a periodic resolution of $k$. Shifting by one term along the resolution gives a chain lift of $\xi$, so for trivial modules $E,F$,
\begin{equation}\label{eq:period}
 \Ext_D^l(E,F)=\Hom_k(E,F)\xi^l,\qquad
 (v\xi^a)(w\xi^b)=vw\xi^{a+b}.
\end{equation}

\subsection{Targets with cohomology supported at the two ends}

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
Let $\pi:Y_0\to Y_0/\im\varphi_0$ and $\rho=\pi K_T\varphi_d$. If there is a solution $P'\to T$, set $L_i=\tau_{\le i}P'$ and $L=L_{d-1}$. Naturality of truncation gives
\[
\begin{array}{ccccccc}
 L&\longrightarrow&P'&\longrightarrow&U_d&\xrightarrow{\lambda}& L[1]\\
 \downarrow u&&\downarrow&&\downarrow\varphi_d&&\downarrow u[1]\\
 W_0&\longrightarrow&T&\longrightarrow&W_d&\xrightarrow{\kappa}&W_0[1].
\end{array}
\]
Let $\mathcal H(B)=[k[-d],B]$. Under the identifications in~\eqref{eq:period}, including $\mathcal H(U_d)=X_d$, the map $K_T\varphi_d$ is the composite
\[
 X_d\xrightarrow{\lambda_*}\mathcal H(L[1])
 \xrightarrow{u[1]_*}\mathcal H(W_0[1])=Y_0.
\]
The map $u$ induces, on $L_0\simeq U_0$, the map $\varphi_0$, so postcomposition with $\pi$ kills the image of $\mathcal H(L_0[1])$. Let $B_i$ be the image of $\mathcal H(L_i[1])$ in $\mathcal H(L[1])$. For $1\le i\le d-1$, applying $\mathcal H$ to the shifted truncation triangle gives
\[
 \dim(B_i/B_{i-1})\le\dim\mathcal H(U_i[1])
 =\dim\Ext_D^{d-i+1}(k,X_i)=\dim X_i .
\]
Summing gives~\eqref{eq:rank}, without requiring $L$ to split.

Conversely, the rank bound ensures that $\rho$ factors through $B=\bigoplus_{0<i<d}X_i$. Write $\rho=\bar v b$ with $b:X_d\to B$ and $\bar v:B\to Y_0/\im\varphi_0$, and lift $\bar v$ along $\pi$ to $v:B\to Y_0$. Then the image of $K_T\varphi_d-vb$ is contained in $\im\varphi_0$, so we can write
\[
 K_T\varphi_d=\varphi_0 w+\sum_{0<i<d}v_i b_i,
 \qquad w:X_d\to X_0,\quad b_i:X_d\to X_i,\quad v_i:X_i\to Y_0 .
\]
Take $L=\bigoplus_{0\le i<d}U_i$ and define the components of $u:L\to W_0$ and $\lambda:U_d\to L[1]$ as follows:
\[
 \begin{array}{c|cc}
 & i=0&0<i<d\\ \hline
 u|_{U_i}&\varphi_0&v_i\xi^i\\
 \lambda_i&w\xi^{d+1}&b_i\xi^{d+1-i}
 \end{array}
\]
By~\eqref{eq:period}, we have $u[1]\lambda=\kappa\varphi_d$. Complete $\lambda$ to a triangle $L\to P'\to U_d\xrightarrow{\lambda}L[1]$, then complete the comparison of triangles to obtain $P'\to T$. Then apply Lemma~\ref{lem:finite} and Theorem~\ref{thm:rebuild}.
\end{proof}

Assume $f_{m-1}$ is surjective. If trivial direct summands may be added in any intermediate degree, the minimum total dimension that must be added is
\[
 \max\left\{0,\rank\rho-\sum_{0<i<d}\dim X_i\right\}.
\]
For example, let $d=3$ and $K_T=\varphi_3=1_{k^3}$, and let $\varphi_0:k\to k^3$ be the inclusion into the first coordinate. Take $X_1=X_2=k$, let $w,b_1,b_2$ be the three coordinate projections, and let $v_1,v_2$ be the inclusions into the last two coordinates. Then $u[1]\lambda=1_{k^3}\xi^4$. Each of the two intermediate degrees contributes one dimension.

\begin{proposition}\label{prop:high}
For every $d\ge2$, there is an increasing diagram of submodules on $d+2$ individually fixed indices such that $H^1C=H^{d+1}C=k$, all other cohomology vanishes, and~\eqref{eq:ss} has, for $Y=C,W=k$, a nonzero differential $d_{d+1}^{0,d+1}$.
\end{proposition}

\begin{proof}
Let $T_d$ be the complex whose terms in degrees $0,\ldots,d$ are all $D$ and whose differentials are all multiplication by $\epsilon$. Its truncation class is given by the exact sequence
\[
 0\longrightarrow k\xrightarrow{1\mapsto\epsilon} D
 \xrightarrow{\epsilon}\cdots\xrightarrow{\epsilon} D
 \longrightarrow k\longrightarrow0,
\]
which is the splice of $d+1$ copies of $\xi$. For $T_d$, apply~\eqref{eq:stair}; the first $d+1$ components may be taken to be $b_p=1_D$, $0\le p\le d$. The final term $b_d\epsilon$ represents $1\in k$ in the lowest degree. Since the second page has only rows $0,d$, for $2\le l\le d$ there is no nonzero differential out of the source or into the target. Thus
\[
 d_{d+1}^{0,d}:E_{d+1}^{0,d}\to E_{d+1}^{d+1,0},
 \qquad 1\longmapsto1 .
\]

Take $P=T_d[-1]$, $A=R(P)$, and $A_S=R_S(P)$. Explicitly, for each face with $|J|\ge2$, take one copy of $D$ and quotient by
\[
 \sum_{j\in J}E_{J\setminus\{j\}}(u)=E_J(\epsilon u)
 \qquad(|J|\ge3,\ u\in D),
\]
and take the sum of the images of the copies indexed by $J\subseteq S$ to be $A_S$. By~\eqref{eq:normal}, $\dim_k A_S=2(2^{|S|-1}-1)$. When $d=2$, the dimensions of the terms of the complex are $0,12,24,14$. By Lemma~\ref{lem:qiso}, $\lambda_P$ induces an isomorphism of spectral sequences column by column, so the differential remains nonzero after the shift.
\end{proof}

For this diagram there is no solution with $X_d=k$, $\varphi_d=1$, and $X_i=0$ for $i<d$. After adding one copy of $k$ in any intermediate degree, taking $u=\xi^i,\lambda=\xi^{d+1-i}$ gives a realization. At the highest-degree step of the enlarged problem, one uses the cone of the comparison map already chosen in the lower degrees.

\subsection{Three degrees allowing intermediate cohomology}

Let $d=2$ and retain the notation of Theorem~\ref{thm:triple}. Write $\alpha=A_0\xi^2$ and $\beta=B_0\xi^2$. Then $A_0B_0=0$. If $y\in\ker B_0$, regard $y$ as a map $k[-2]\to W_2$. Since $q[1]\mu y=0$, we can choose $z_y:k[-2]\to W_0[1]$ such that $j[1]z_y=\mu y$. The exact sequence
\[
 [k[-2],W_1]\xrightarrow{\alpha_*}[k[-2],W_0[1]]
 \xrightarrow{j[1]_*}[k[-2],M[1]]
\]
has first arrow $A_0$ in periodic coordinates. Thus the coset of $z_y$ defines a linear map
\[
 \theta:\ker B_0\longrightarrow Y_0/\im A_0 .
\]
Set $K=\ker(B_0\varphi_2)$ and define
\[
 T_\varphi:K\xrightarrow{\varphi_2}\ker B_0
 \xrightarrow{\theta}Y_0/\im A_0
 \longrightarrow Y_0/(\im A_0+\im\varphi_0).
\]

\begin{theorem}\label{thm:threeRank}
Under the hypotheses of this section and the surjectivity condition in the highest degree, simultaneous realization in the three degrees is possible if and only if
\begin{equation}\label{eq:rank3}
 \begin{aligned}
 \im(A_0\varphi_1)&\subseteq\im\varphi_0,\\
 \im(B_0\varphi_2)&\subseteq\im\varphi_1,\\
 \rank T_\varphi&\le\dim\ker\varphi_1 .
 \end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
Use~\eqref{eq:period} to write $a,b$ as matrices and fix a pair satisfying~\eqref{eq:adj}. In these coordinates, the sum of the first two terms of~\eqref{eq:indet} consists of all maps with values in $\im A_0+\im\varphi_0$, and the third term consists of all maps that factor through $b$. After quotienting by the first two terms, $z$ factors through $b$ if and only if it vanishes on $\ker b$, since every linear map on $\im b$ extends to $X_1$.

If $x\in\ker b$, then $x\in K$. Regard $x$ as a map $k[-2]\to U_2$; since $p[1]\lambda x=0$, exactness gives $w_x:k[-2]\to U_0[1]$ with $\lambda x=i[1]w_x$. Hence
\[
 j[1]zx=\mu\varphi_2x-j[1]\varphi_0[1]w_x .
\]
Thus the restriction of $z$ in the above quotient is exactly $T_\varphi|_{\ker b}$. This shows that the last obstruction vanishes if and only if $\ker b\subseteq\ker T_\varphi$. If a comparison exists, Theorem~\ref{thm:triple} gives such a pair with vanishing obstruction. The kernel inclusion then makes $T_\varphi$ factor through $b(K)$. Since $\varphi_1 b=B_0\varphi_2$ gives $b(K)\subseteq\ker\varphi_1$, we obtain $\rank T_\varphi\le\dim\ker\varphi_1$. The two inclusions follow directly from the adjacent equations.

Conversely, choose a section $s_0:\im\varphi_0\to X_0$ of $\varphi_0:X_0\twoheadrightarrow\im\varphi_0$, and set $a=s_0 A_0\varphi_1$. Choose an injection $\ell:\im T_\varphi\to\ker\varphi_1$. On $K$ set $b=\ell T_\varphi$, and on a complementary subspace lift $B_0\varphi_2$ through $\varphi_1$. Then
\[
 \varphi_1 b=B_0\varphi_2,\qquad ab=s_0A_0B_0\varphi_2=0,\qquad
 \ker b\subseteq K,\quad \ker b\subseteq\ker T_\varphi .
\]
Apply Theorem~\ref{thm:triple}.
\end{proof}

\begin{example}\label{ex:fourcycle}
Let $\sigma$ act on the four indices by $(13)(24)$. Take $A=D$, assign zero to the vertices and the two diagonals, assign $\epsilon D$ to the four edges and all three-element faces, and assign $D$ to the full face. Order the edges as $12,23,34,14$ and the three-element faces by their missing vertices. The complex is
\[
 k^4\xrightarrow{d^1}k^4\xrightarrow{d^2}D,\qquad
 d^1=\begin{pmatrix}0&1&1&0\\0&0&1&1\\1&0&0&1\\1&1&0&0\end{pmatrix},
 \qquad d^2(y)=\epsilon\sum_i y_i .
\]
We have $\ker d^1=k\mathbf1$, $\im d^1=\ker d^2$, and $\coker d^2=D/\epsilon D$, generated by the class $[1]$. Using the periodic resolution, choose $y=(1,0,0,0)$ and $x=(1,1,0,0)$ to obtain
\[
 d^2 y=\epsilon,\qquad d^1x=\epsilon y=(1,0,1,0),\qquad
 \epsilon x=\mathbf1 .
\]
If we instead choose $y'=y+d^1w$, then $x'=x+\epsilon w+c\mathbf1$ and the last term is unchanged. Hence $d_3([1])\ne0$, that is, $\theta=1$. If $X_0=X_1=0$ and the identity is prescribed in the highest degree, then~\eqref{eq:adj} holds, but the obstruction in $\Ext_D^3(X_2,Y_0)$ is nonzero. If we add $X_1=k,\varphi_1=0$, the obstruction persists when $b=0$, whereas when $b=\xi^2$,
\[
 \Ext_D^1(X_1,Y_0)b=k\xi^3=\Ext_D^3(X_2,Y_0),
\]
so realization is possible.

Take the direct sum of two copies of this diagram and add a diagram that takes the value $k$ on the two three-element faces obtained by omitting $1$ and $3$, respectively, and on the full face, and is zero on all other faces. The added differential is the summation map $k^2\to k$, so $Y_0=Y_2=k^2$ and $Y_1=k$, with $A_0=B_0=0$ and $\theta=1_{k^2}$. Take $X_0=0,\varphi_2=1$ and let $\varphi_1:k^2\to k$ be the first projection. Then
\[
 \rank T_\varphi=2>1=\dim\ker\varphi_1.
\]
After adding one dimension to $X_1$, we can take $b(x,y)=(0,x,y)$. In general, if highest-degree surjectivity and both inclusions hold, the minimum dimension of a direct summand to add to $X_1$, with $\varphi_1$ extended by zero on it, is
\[
 \max\{0,\rank T_\varphi-\dim\ker\varphi_1\}.
\]
If an inclusion fails, adding such a summand does not change the corresponding image.
\end{example}

\begin{example}[Counting matrices over the field of two elements]\label{ex:enumerate}
Let $X_i=Y_i=\mathbf F_2^2$ for $i=0,1,2$, and take these three degrees to lie below the highest degree of the realization problem. For $A_0B_0=0$, classifying by $\rank A_0=0,1,2$ gives $16+9\cdot4+6=58$ matrix pairs. Choose any $\Gamma:Y_2\to Y_0$ and obtain $\theta$ by restricting this map to $\ker B_0$ and passing to the quotient. Using matrices times powers of the chain translation on the periodic resolution as representatives, we find that $\alpha\beta$ is already zero at the cochain level and can take $\gamma=\Gamma\xi^3$.

For each tuple $(A_0,B_0,\Gamma,\varphi_0,\varphi_1,\varphi_2)$, enumerate all pairs $a,b$ satisfying~\eqref{eq:adj}, including $ab=0$. If the first two equations admit a solution, we can keep $b$ and take $a=s_0A_0\varphi_1$ as in the proof of Theorem~\ref{thm:threeRank} to obtain $ab=0$. By~\eqref{eq:massey}, a comparison exists if and only if some such pair satisfies
\[
 \Gamma\varphi_2\in
 \{A_0r+\varphi_0 w+vb:r,w,v\in M_2(\mathbf F_2)\}.
\]
The accompanying script \texttt{verify\_II.py} computes these sums directly and compares the result with~\eqref{eq:rank3}. The two criteria agree for every tuple. The counts are
\[
 \begin{array}{lr}
 \text{All inputs}&58\cdot16^4=3\,801\,088\\
 \text{Satisfying the first two equations in~\eqref{eq:adj}}&2\,092\,672\\
 \text{Of these, failing the full criterion}&108\,432\\
 \text{Simultaneously realizable}&1\,984\,240
 \end{array}
\]
Different $\Gamma$ can induce the same $\theta$, so we count tuples of matrices.
\end{example}



\begin{thebibliography}{99}
\raggedright
\bibitem{Aur} D.~Auroux, A beginner's introduction to Fukaya categories,
in \emph{Contact and Symplectic Topology}, Bolyai Soc. Math. Stud., vol.~26,
Springer, 2014, pp.~85--136.
\href{https://doi.org/10.1007/978-3-319-02036-5_3}{doi:10.1007/978-3-319-02036-5\_3}.
\href{https://arxiv.org/abs/1301.7056}{arXiv:1301.7056}.
\bibitem{BKS} D.~J. Benson, H.~Krause and S.~Schwede,
Realizability of modules over Tate cohomology,
\emph{Trans. Amer. Math. Soc.} \textbf{356} (2004), 3621--3668.
\href{https://doi.org/10.1090/S0002-9947-03-03373-7}{doi:10.1090/S0002-9947-03-03373-7}.
\bibitem{GI} F.~Cai, \emph{Simultaneous Realization of Connecting Homomorphisms and Extensions by Subgroup Arrangements},
\href{https://hexagonmath.org/2612.10785v1}{Hexagon:2612.10785v1} (2026).
\bibitem{Mas} T.~Maszczyk, \emph{Distributive lattices and cohomology},
\href{https://arxiv.org/abs/0811.3997v2}{arXiv:0811.3997v2} (2009).
\bibitem{May} J.~P. May, Matric Massey products,
\emph{J. Algebra} \textbf{12} (1969), 533--568.
\href{https://doi.org/10.1016/0021-8693(69)90027-1}{doi:10.1016/0021-8693(69)90027-1}.
\bibitem{Wei} C.~A. Weibel, \emph{An Introduction to Homological Algebra},
Cambridge Studies in Advanced Mathematics, vol.~38, Cambridge University Press, 1994.
\href{https://doi.org/10.1017/CBO9781139644136}{doi:10.1017/CBO9781139644136}.
\end{thebibliography}
\end{document}